\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[textwidth=158mm,textheight=243mm,centering]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,mathrsfs}
\usepackage{enumitem,booktabs,microtype,needspace,array,tabularx,graphicx}
\usepackage[dvipsnames]{xcolor}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc,positioning,fit,decorations.pathreplacing}
\usepackage{xurl}
\usepackage[colorlinks=true,allcolors=MidnightBlue,bookmarksnumbered=true,pdfstartview=FitH]{hyperref}
\usepackage{bookmark}
\hypersetup{pdfauthor={Eren Ercan},pdftitle={Euler characteristic and homotopy at a fixed profinite completion of a cubic ring}}
\microtypesetup{expansion=false}
\setlist{itemsep=2pt,topsep=4pt,leftmargin=2.1em}
\allowdisplaybreaks[2]
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{definition}
\newtheorem{question}{Question}

\theoremstyle{remark}

\definecolor{ink}{HTML}{145574}
\newcommand{\A}{\mathbb A}\newcommand{\Z}{\mathbb Z}\newcommand{\C}{\mathbb C}
\newcommand{\G}{\mathbb G_m}\newcommand{\Q}{\mathbb Q}\newcommand{\F}{\mathbb F}
\DeclareMathOperator{\CH}{CH}

\newcommand{\R}{\mathbb R}
\DeclareMathOperator{\Fix}{Fix}
\title[Euler characteristic and profinite cubic rings]{Euler characteristic and homotopy at a fixed profinite completion of a cubic ring}
\author{Eren Ercan}
\email{eren321@gmail.com}
\begin{document}
\begin{abstract}
Equal Euler characteristic is necessary and sufficient for finite
connected complexes to occur, after a common suspension and addition
of a common lower wedge summand, on smooth affine cubics with isomorphic
profinite coordinate rings. The dimension gap is arbitrary. The
cubics agree on all local rings, and equal integral homology gives
equal integral motives. We realize all finite stable maps on retracts
of closed coordinate inclusions, and separate stable homotopy groups
even when all primary Steenrod operations agree. For finite group
actions the corresponding obstructions at fixed twisted point counts
are the cyclic fixed-point Euler characteristics. For equivariantly isomorphic profinite rings the exact
criterion is equality of every subgroup fixed-point Euler
characteristic, also for a finite group acting together with complex
conjugation. We also prescribe real summands on integral forms of
one complex cubic.
\end{abstract}
\maketitle
\tableofcontents

\section{The Euler characteristic criterion}
What topological information about a complex variety survives in
the profinite completion of its integral coordinate ring? We first
classify the homotopy summands that can vary with this ring fixed.
Theorem~\ref{thm:main} sharpens the common summand to a wedge of
spheres for Moore spaces. Theorem~\ref{thm:maps} realizes finite
stable maps by closed inclusions. With symmetries the obstruction
becomes a list of fixed-point Euler characteristics
(Theorems~\ref{th:G} and~\ref{th:conj}).

For connected finite pointed CW complexes $T_1,\dots,T_l$, consider the
possibility of realizing
\[
                   Y_i(\C)\simeq W\vee\Sigma^b T_i .
\]
Both the suspension degree $b$ and the finite pointed space $W$ must be
common to the list. All coordinate rings are unital and their profinite
completions are taken with respect to all ideals of finite index and carry their inverse-limit topology.

\begin{theorem}\label{th:euler}
The following are equivalent.
\begin{enumerate}
\item The $T_i$ have the same Euler characteristic.
\item For every sufficiently large $b$, such realizations exist on smooth
affine cubic hypersurfaces over $\Z$ whose coordinate rings have isomorphic
profinite completions.
\item For some common $b,W$, such realizations exist on affine schemes
of finite type over $\Z$ whose coordinate rings have isomorphic profinite
completions.
\end{enumerate}
For any $g\ge1$ one may require that $W$ have a finite CW model of
dimension at most $b-g$, after adjusting the threshold on $b$.
In (2) the hypersurfaces are covered by opens isomorphic over $\Z$ to
opens of affine space. Their coordinate rings and all geometric fibres are factorial. All the monomials of degree three are disjoint products of
three distinct variables. The schemes have isomorphic finite stratifications
over $\Z$, and their point functors are naturally isomorphic on local rings
with local homomorphisms and on finite rings with all homomorphisms.
If the $T_i$ have isomorphic graded integral homology, the cubics have
isomorphic integral motives over every field.
\end{theorem}

\begin{figure}[htbp]
\centering
{\renewcommand{\arraystretch}{1.22}\begin{tabular}{@{}lcc@{}}\toprule Pointed input $T$ & $\widetilde H_n(T;\mathbb Z)$ & $\chi(T)$\\\midrule
A point & $0$ & $1$\\
$M(\mathbb Z/2,n)$ & $\mathbb Z/2$ & $1$\\
$M(\mathbb Z/3,n)$ & $\mathbb Z/3$ & $1$\\\bottomrule\end{tabular}}
\caption{For $n\ge1$ each Moore space has one cell in each of dimensions $n$ and $n+1$ in addition to its basepoint. Their contributions to Euler characteristic cancel. Choosing gap greater than one puts all three displayed groups in degree $b+n$ above the common summand.}\label{fig:euler}
\end{figure}

\begin{center}\small
\begin{tabularx}{\linewidth}{@{}lX@{}}\toprule
Input & Comparison of the cubics\\\midrule
Equal Euler characteristics & The full prescribed spaces occur on summands at one profinite completion (Theorem~\ref{th:euler}).\\
A wedge-additive invariant & If suspension acts invertibly, recovery from the profinite ring or the multiset of local rings forces $I(T)=\widetilde\chi(T)I(S^2)$ (\hyperref[cor:invariant]{Corollary~\ref*{cor:invariant}}).\\
A stable sphere attachment & Its order measures a difference between stable homotopy groups, even with equal integral motives (Corollary~\ref{cor:stem}).\\
A prescribed integer $N$ & The same comparison can be made formally affine modulo every $N^j$ (Corollary~\ref{cor:formal}).\\\bottomrule
\end{tabularx}
\end{center}

Katz's zeta-equivalence theorem \cite[Thm.~1(2)]{Katz} gives (3)$\Rightarrow$(1).
Indeed every unital homomorphism from the coordinate ring to a finite field factors through a finite quotient and extends uniquely and continuously to the profinite completion. Thus the common completion gives the same numbers of points over every finite field. Hence the two classes are zeta-equivalent over $\Z$ in
Katz's sense, so their complex Hodge--Deligne polynomials agree.
At $(1,1)$ this gives the common Euler characteristic. The formula
$\widetilde\chi(Y_i)=\widetilde\chi(W)+(-1)^b\widetilde\chi(T_i)$ proves
the necessity. The construction below proves sufficiency.

\section{Cancelling the proper vertex restrictions}

Choose simplicial models $K_i$ of the $T_i$ on a common labelled vertex
set $V=[n]$, all singletons present. Adding a new vertex and one edge to
an existing vertex preserves the homotopy type, so any sufficiently
large $n$ is permitted. For $S\subseteq V$, let $K_S$ denote the induced
subcomplex on $S$. Define
\[
          D_S(K)=K_S*\Delta(V\setminus S)
\]
with $\Delta$ the full simplex. For any complex $D$, its face enumerator
$F_D(z)=\sum_{B\in D}z^{|B|}$ includes the empty face.

\begin{lemma}\label{lem:sign}
For each $a$ form a list $\mathcal D_a$ of complexes. Include
$D_S(K_a)$ when $n-|S|$ is even and $D_S(K_i)$ for every $i\ne a$ when
$n-|S|$ is odd. Each list has $l2^{n-1}$ entries. If the Euler
characteristics agree then the aggregate face enumerators of the lists
agree. Among the subcomplexes $K_{i,J}$ indexed by $\varnothing\ne
J\subseteq S$ in the lists, all proper $J$ have identical multiplicities.
For $J=V$ only $K_a$ occurs, once.
\end{lemma}
\begin{proof}
For fixed $J\subsetneq V$ the supersets $S$ occur equally often in the two
parities, by toggling a vertex outside $J$. For the enumerators use
\[
\begin{split}
 \sum_{S\subseteq V}(-1)^{n-|S|}F_{D_S(K)}(z)
 &=\sum_{B\in K}z^{|B|}
       \sum_{S\supseteq B}(-1)^{n-|S|}(1+z)^{n-|S|}\\
 &=(-z)^n\sum_{B\in K}(-1)^{|B|}
   =(-z)^n(1-\chi(K)).
\end{split} \tag{1}\label{euler:alternating}
\]
The difference between lists $a$ and $a'$ is the difference between these
expressions for $K_a$ and $K_{a'}$.
\end{proof}

\section{Disjoint closed sets in one affine space}\label{euler:cubic}

For a complex $D$ put $f_{\sigma}=\prod_{j\notin\sigma}x_j$ for its
facets $\sigma$, and write $Z_D\subset\A^n_\Z$ for the common zero
scheme. The complement $U_D$ consists, over fields, of the points whose
set of zero coordinates is in $D$. Choose $r$ with $2^r\ge l2^{n-1}$.
Index the entries of each list by distinct binary tuples $p\in\{0,1\}^r$
and fill unused positions by $\Delta(V)$, for which $Z_D$ is empty.
Let $D_p$ denote the complex in position $p$. In
$P=\A^n\times\A^r$, with coordinates $x,t$, take the centre
\[
 Z=\coprod_{p} Z_{D_p}\times\{p\}.
\]
Its equations are $t_j(t_j-1)$ for $1\le j\le r$, together with
$\delta_p(t)f_\sigma(x)$ at each $p$ over its facets, where
\[
 \delta_p(t)=\prod_{p_j=1}t_j\prod_{p_j=0}(1-t_j).
\]
The quotient by the first equations is a direct product of $2^r$ rings
over $\Z$; the displayed functions give the indicated ideals factorwise.

Compute these polynomials by addition and multiplication, giving each
multiplication of affine operands $L,M$ three fresh variables $u,v,z$
and the equations $u-L,\ v-M,\ uv-z$. Impose the affine final outputs;
denote the row of all equations by $g=(g_1,\ldots,g_e)$. Add variables
set to zero and redundant zero equations so that the number $h$ of new
coordinates and $e$ are common, with $h\ge2$. Include one multiplication
if necessary. Take the single cubic
\[
                       Y=\left\{\sum_{j=1}^e w_jg_j=1\right\}.
\]
A triangular change sends the circuit variables to their gate errors.
The input polynomials in these coordinates differ from their original
values by multiples of the errors. Elementary changes in $w$ subtract
these multiples. Consequently the graph is $Z\times0\subset
P\times\A^h$, and the row can equally be taken to be the $h$ error
coordinates followed by the original equations and any zero entries.
The projection of $Y$ onto the open complement of this graph is a
locally trivial affine bundle of rank $e-1$: solve on each open where a
listed entry is invertible.

In fact $D(g_j)\subset Y$ is isomorphic to $D(g_j)\times\A^{e-1}$
with the latter $D(g_j)$ in the base affine space. These charts cover $Y$,
so the cubics are uniformly rational over $\Z$ and smooth. On the
total scheme and each field fibre the open complement is regular
and its omitted locus has codimension at least two. Its divisor class
group is zero, since affine space over either base is factorial.
Affine-bundle invariance of $\mathrm{CH}^1$ on these regular schemes
gives factoriality of $Y$. In fact all higher-codimension ordinary Chow
groups vanish by localization from affine space and affine-bundle
invariance.

\paragraph{Arithmetic comparison.}
Let $R$ be a nonzero local ring and $\mathfrak m$ its maximal ideal. In
the straightened presentation, if some error coordinate is a unit, solve
for its multiplier, using the first such coordinate on all sides. If all
errors are nonunits but some $t_j(t_j-1)$ is a unit, solve in that row
instead, taking the first such $j$. These pieces are common.
Otherwise the residues of $t$ give a unique binary point $p$. The factor
$\delta_p(t)$ is a unit and the other binary factors are nonunits. Put
$B=\{j:x_j\in\mathfrak m\}$. A solution exists exactly when $B\in D_p$.
By Lemma~\ref{lem:sign}, the pairs $(p,B)$ on any two sides have the same
counts in each cardinality $|B|$. Fix a matching by sizes. For matched
$(p,B),(p',B')$, flip $t_j$ to $1-t_j$ wherever the tuples disagree,
and permute $x$ to carry $B$ to $B'$. Pick on each side a facet containing
the designated face and solve for its multiplier. The remaining $e-1$
multipliers are free and are matched in fixed order. Reversing the
choices gives the inverse. Local maps preserve units and nonunits, so
these bijections are natural; they can be chosen through one reference
list for the whole family.

Over $\Z$ the same finite matching gives isomorphic locally closed strata:
use the vanishing of the preceding error entries or selector entries and
invert the entry used for elimination. Where all such entries vanish,
the binary selector is constant and each $x$ has the indicated vanishing
pattern. Finite rings are finite products of local rings. A map into a
nonzero finite local factor selects one source factor by idempotents;
the resulting local-to-local map preserves maximal ideals by nilpotence.
Thus the point functors agree on finite rings with all unital maps. Taking
the compatible finite quotients of either coordinate ring gives inverse
continuous isomorphisms of the profinite completions.

\begin{corollary}\label{cor:stalks}
The underlying scheme points of any two cubics in the family admit a
bijection which matches their local rings as local $\Z$-algebras.
Each matched pair has isomorphic Zariski neighbourhoods over $\Z$.
\end{corollary}
\begin{proof}
On local rings with local maps, the point functor of any scheme $X$ is
the coproduct of $\operatorname{Hom}_{\rm loc}(\mathcal O_{X,x},-)$
over $x\in |X|$, by taking the image of the closed point. A natural
transformation from one such summand into the coproduct for $Y$
selects a unique summand by evaluation at the identity. Applying this
also to the inverse matches the points and identifies the respective
local rings by Yoneda. The corresponding local isomorphism of integral
finite-type $\Z$-schemes spreads to neighbourhoods: use the induced
isomorphism of function fields to identify both affine coordinate rings
in one field. Their generators and the generators in the inverse
direction have denominators invertible at the matched points. The
resulting inverse rational maps are defined there, so restricting their
domains gives the desired isomorphic opens.
\end{proof}

For smooth affine $\Z$-schemes of a common pure relative dimension,
the profinite conclusion alone already follows from the finite-field
counts. A finitely generated ring has profinite completion equal to the
product of its completions at maximal ideals \cite[Lem.~2.1]{JZ}.
For a closed point with residue field $\F_q$ the smooth completed local
ring is $W(\F_q)[[t_1,\ldots,t_d]]$, where $W$ denotes Witt vectors
and $d$ is the relative dimension. Indeed $p$ and lifts of regular
parameters of the smooth special fibre form a regular system of
parameters, so the unramified Cohen structure theorem gives this formula.
M\"obius inversion of the counts over $\F_{p^j}$ recovers the number
of points of each residue degree above $p$. This yields the matched
completed factors. Corollary~\ref{cor:stalks} also matches the
uncompleted local rings at every scheme point.

\begin{corollary}\label{cor:invariant}
Let $I$ be a pointed homotopy invariant on connected finite complexes
with values in an abelian group $G$. Suppose $I$ is additive on finite
wedges and $I(\Sigma T)=u(I(T))$ for an automorphism $u$ of $G$.
If $I(Y(\C))$ on the cubics in Theorem~\ref{th:euler} is determined
by the profinite coordinate ring, or by the multiset of local
$\Z$-algebras over all scheme points, then
\[
                        I(T)=\widetilde\chi(T)\,I(S^2)
\]
for every connected finite pointed complex $T$.
\end{corollary}
\begin{proof}
For $T,T'$ with equal Euler characteristics the constructed cubics have
equal $I$. Wedge additivity cancels $I(W)$ and applying $u^{-b}$ then gives
$I(T)=I(T')$. Every integer is realized as the reduced Euler
characteristic of a connected finite complex, by wedges of circles or
two-spheres. Thus $I(T)=f(\widetilde\chi(T))$ for a function
$f:\Z\to G$. Taking wedges shows that $f$ is additive, and
$f(1)=I(S^2)$.
\end{proof}

\section{Homotopy and integral motives}

Fix a field and work in pointed unstable motivic homotopy. Write
$S^{a,b}=S_s^{a-b}\wedge\G^{\wedge b}$, where $S_s$ is the simplicial
circle; write $\Sigma_s$ for its suspension. All complements in the
calculation have a basepoint, given by taking all $x_j=1$ and choosing
fixed remaining coordinates. The unit fibre has a section over a unit
error coordinate. These choices agree up to the cone paths in the join
below. For a constant simplicial complex, $|K|$ denotes its simplicial
homotopy type. A choice of vertex gives a basepoint; after a suspension
one may equivalently use an unreduced suspension pointed at a pole.

\begin{lemma}\label{lem:split}
With $d=h+r$ the pointed cubic in list $a$ admits the splitting
\[
 (Y_a,y_a)\simeq
 \bigvee_{\substack{(i,S)\text{ in list }a\\ \varnothing\ne J\subseteq S}}
       S^{2d+|J|+1,d+|J|}\wedge |K_{i,J}| .
 \tag{2}\label{euler:susp}
\]
\end{lemma}
\begin{proof}
Put $U=P\setminus Z$. The open complement of $Z\times0$ is covered by
$U\times\A^h$ and $P\times(\A^h-0)$, with intersection
$U\times(\A^h-0)$. Contracting the affine factors identifies the homotopy
pushout with the join $U*(\A^h-0)$. The pointed join equivalence and
$\A^h-0\simeq S^{2h-1,h}$ identify $Y$ with $S^{2h,h}\wedge U$.

The quotient $P/U\simeq\Sigma_s U$ splits as a wedge of the contributions
from $Z_{D_p}\times\{p\}$. Indeed cover $P$ by the opens removing all but
one of the disjoint closed sets. Every pairwise intersection is $U$.
Zariski descent gives the wedge after quotienting by $U$. Each term
identifies by the same excision with $P/(P\setminus(Z_{D_p}\times\{p\}))$.
This last quotient is the smash
\[
    (\A^n/U_{D_p})\wedge(\A^r/(\A^r-\{p\}))
                 \simeq (\Sigma_s U_{D_p})\wedge S^{2r,r}
\]
by the two product opens covering its complement. Here contractibility
of the affine spaces identifies the first cofiber with a reduced
suspension. Since $h\ge1$ a simplicial suspension is already present,
so the calculation gives $Y\simeq\bigvee_p S^{2d,d}\wedge U_{D_p}$.

Finally $U_D$ is the polyhedral product $(\A^1,\G)^D$ by its opens
indexed by faces. Hornslien's abstract splitting \cite[Cor.~4.6]{Horn}
applied in the cartesian closed motivic category gives
\[
 \Sigma_s U_D\simeq
   \bigvee_{\varnothing\ne J\subseteq V}S^{|J|+2,|J|}\wedge |D_J|.
\]
The formula over every field uses this abstract result and the
contractibility of $\A^1$; over $\C$ this recovers the topological
moment-angle splitting \cite{BP,BBCG}. If $D=D_S(K)$ and $J$ meets the
complement of $S$, then $D_J$ is a cone. For $J\subseteq S$ it is
$K_J$. A spare simplicial suspension in $S^{2d,d}$ gives \eqref{euler:susp}.
\end{proof}

In \eqref{euler:susp} all proper vertex contributions form a common pointed space
by Lemma~\ref{lem:sign}. The one remaining term is
$S^{2d+n+1,d+n}\wedge |K_a|$. Complex realization gives
$b=2d+n+1$ and proves Theorem~\ref{th:euler}. One can increase $h$
one by one, and one can choose two consecutive values of $n$ by adding
a pendant edge. This gives every sufficiently large $b$ of either
parity. The real realization of the same formula has full-vertex
suspension degree $d+1$, since $\G(\R)\simeq S^0$. Thus for the same
schemes their real loci have homotopy types $W_{\R}\vee\Sigma^{d+1}T_a$,
where $W_{\R}$ is common. By increasing $h$, both real and complex
connectivities can exceed any preassigned bound.

For the integral motive, the motive of a constant finite simplicial
space, reduced at a vertex, is its reduced integral chain complex
tensored with the unit motive. This follows by applying the motive
functor simplex by simplex; a finite set gives a sum of units. Bounded
complexes of free abelian groups with isomorphic graded homology are
chain-homotopy equivalent by Smith normal form. Apply this to the
full-vertex terms of \eqref{euler:susp} and add the common summands and the unit.
This gives the asserted integral motivic isomorphisms, in particular
in every bidegree of higher Chow groups. The final section distinguishes both motivic and topological operations on examples with these motivic isomorphisms.

\paragraph{Isolating the entire upper range.}
Replace each vertex coordinate by a block $x_i\in\A^k$. The indicated
support of a block tuple is the set of blocks identically zero. For a
facet $\sigma$ use all monomials formed by picking one coordinate in each
block outside $\sigma$ and multiplying them. These generate the open
condition that each of those blocks has a nonzero coordinate. The
comparison on local rings permutes entire blocks, and within each block
outside the chosen facet it uses the first unit coordinate. The same
choice on the analogous locally closed pieces gives the scheme
stratifications. Equation~\eqref{euler:alternating} still matches faces at each size.

The polyhedral product now uses $(\A^k,\A^k-0)$ with punctured factor
$S^{2k-1,k}$. The abstract splitting used in Lemma~\ref{lem:split}
therefore replaces the sphere in \eqref{euler:susp} by
\[
             S^{\,2d+(2k-1)|J|+1,\ d+k|J|}.
\]
Let $D$ bound the dimensions of the simplicial inputs, including possible
pendant edges. Then the complex full-vertex suspension degree is
$b=2d+(2k-1)n+1$, whereas all proper terms have CW dimension at most
$b-(2k-1)+D$. Choosing $2k-1\ge D+g$ puts the entire common summand in
dimensions at most $b-g$. The coefficient $2k-1$ is odd, so two
consecutive vertex counts and arbitrary increases of $h$ still give both
parities and all sufficiently large $b$. In particular the entire group
$\widetilde H_{b+j}(Y_a(\C);G)$ identifies with
$\widetilde H_j(T_a;G)$ for all $j\ge0$ and all abelian coefficients.
The same proof holds in cohomology. For the real locus the full shift is
$d+(k-1)n+1$ and the loss on a proper term is at least $k-1$; increasing
$k$ can impose the same dimensional gap simultaneously in both realizations.

\begin{corollary}\label{cor:formal}
Given an integer $N\ge2$, the common-completion family in
Theorem~\ref{th:euler} can furthermore have compatible scheme isomorphisms
to affine space modulo $N^j$ for every $j\ge1$.
The motivic splitting then holds over every field in which $N$ is
invertible.
\end{corollary}
\begin{proof}
Adjoin one variable $v$ and one entry $Nv-1$ to the row of centre
equations. Over $\Z/N^j$ its finite geometric series gives a polynomial
inverse; solve for its multiplier. The isomorphisms are projection away
from the same multiplier at every level. Over $\Z[1/N]$ translate $v$
by $1/N$, introducing one further zero coordinate and increasing $d$ by
one. In a local ring where $N$ is a nonunit the entry $Nv-1$ is always
a unit on points, so the natural comparison again uses direct elimination.
If $N$ is a unit the translated proof applies. Partitioning the base into
$V(N)$ and $D(N)$ gives the piecewise comparison. The real and complex
shifts acquire one and two further suspensions respectively. In
characteristics dividing $N$ the cubic itself is affine space. The
isomorphism of integral motives for equal-homology inputs is therefore
valid in those characteristics as well.
\end{proof}

\section{Stable attachments at a common profinite completion}

\begin{corollary}\label{cor:stem}
Let $0\ne\alpha\in\pi_j^S$ with $j>0$, and choose a representative
$S^{m+j}\to S^m$ for $m$ sufficiently large. There are smooth factorial
cubic rings over $\Z$ with the same profinite completion and isomorphic
integral motives over every field such that their complex loci, up to
a common wedge summand and common suspension, are its mapping cone
$C_\alpha$ and $S^m\vee S^{m+j+1}$. Their stable homotopy groups differ
in degree $b+m+j$.
\end{corollary}
\begin{proof}
The two complexes have the same integral homology in every degree,
so Theorem~\ref{th:euler} applies. In stem $m+j$ the reduced
suspension spectrum of the cone has group
$\pi_j^S/\langle\alpha\rangle$, by the cofibre sequence and
$\pi_{-1}^S=0$. The split object has $\pi_j^S$.
The latter group is finite by Serre's theorem. The common wedge summand
has finitely generated stable homotopy groups, so the torsion orders in
the indicated degree differ by the order of $\alpha$.
\end{proof}

Taking the nonzero $\eta^2\in\pi_2^S=\Z/2$ gives examples with the same
integral cohomology rings and isomorphic modules over the Steenrod algebra
at every prime. Indeed both spaces are suspensions, hence all products of
positive-degree classes vanish. The two cell degrees differ by three. At
two the only degree-three operation that might connect the two groups
is a combination of composites of lower squares, since
$\mathrm{Sq}^3=\mathrm{Sq}^1\mathrm{Sq}^2$. Every such composite is zero
on the two-cell summand. At odd primes the Bockstein has degree one
and the first reduced power has degree at least four. The common wedge
summand contributes identical operations, while the stable homotopy
groups differ as above. The low stable stem and the Steenrod operations
used here are classical \cite{Hat,Stem}.

In the opposite direction, any prime $p$ can be detected on cubics with
identical integral motives. Take $\mathbb{CP}^p$ and
$\bigvee_{j=1}^pS^{2j}$. For odd $p$, $\mathcal P^1x=x^p$ on the
degree-two generator of the projective space, whereas the operation
is zero on the sphere wedge. At two use $\mathrm{Sq}^2x=x^2$.
Suspension and the common summands preserve this rank difference.

These cubics also distinguish the \emph{motivic} Steenrod operation over
$\C$. Put $w=d+kn$, so the full term is $S^{b,w}\wedge |K|$. With
$\F_p$ coefficients the cohomology of the complex point is
$\F_p[\tau]$, with $|\tau|=(0,1)$. Applying this to the cells of a
constant finite simplicial space $T$ gives
$H^{*,*}(T)=H^*(T;\F_p)\otimes\F_p[\tau]$. Betti realization sends
$\tau$ to $1$ and carries motivic reduced powers to their classical
counterparts \cite[\S3.4, Lemmas 3.53--3.54]{Voev}. Thus for the
weight-zero generator $x$ of the constant $\mathbb{CP}^p$, the motivic
$\mathcal P^1x$ (at two, $\mathrm{Sq}^2x$) equals
$\tau^{p-1}x^p$. On the wedge every projection to a sphere commutes
with the operation, which vanishes on its degree-two class. Bistability
transports this calculation to the cubic in bidegrees
$(b+2,w)\to(b+2p,w+p-1)$. Choosing the gap as above makes the common
terms vanish in these ordinary degrees, because point coefficients are
concentrated in ordinary degree zero. The two ranks are exactly one and
zero. Both cubics are simplicial suspensions in pointed motivic homotopy,
so their reduced diagonals are null. Consequently the isomorphism of
reduced integral motives extends by the identity of the unit to one
preserving the ordinary diagonal and counit. In particular their
bigraded motivic cohomology rings agree as well.

The nine-vertex triangulation of $\mathbb{CP}^2$ \cite[\S2.4]{Gaif}
and the nine-vertex wedge of the boundaries of a tetrahedron and a
$5$-simplex give a direct finite example. The integral simplicial
cochains carry the Alexander--Whitney product. Reducing the differential
and this product modulo two gives square of rank one versus zero.
In the $512$ selector positions of the two-argument construction, the
proper vertex terms cancel with their multiplicities, leaving exactly
one copy of each input on its respective side.

{\small

\section{A common wedge of spheres for Moore summands}
For Moore spaces the signed cancellation argument has a more
explicit form. We need the lower summand itself to be a wedge of
spheres and the construction to carry maps. We give the coordinate
model with those two requirements in view.

Write $M(\Z/m,b)$ for the cofiber of a self-map of degree $m$ of $S^b$.
Its only nonzero reduced integral homology group is $\Z/m$ in degree $b$.

\begin{theorem}\label{thm:main}\label{thm:groups}
For any finite list of finite abelian groups $A_0=0,A_1,\ldots,A_l$
and every sufficiently large integer $b$ there are smooth cubics $Y_i$
over $\Z$ with geometrically rational factorial fibres satisfying the
following properties.
\begin{enumerate}
\item Their factorial coordinate rings have isomorphic profinite
completions. The schemes are piecewise isomorphic over $\Z$ and their
point functors on finite commutative rings are naturally isomorphic.
\item For one finite wedge of spheres $W$ of dimensions below $b$,
\[
 Y_i(\C)\simeq W\vee M(A_i,b),\qquad H_b(Y_i(\C);\Z)=A_i .
\]
Here $M(A,b)$ is the wedge of the Moore spaces for the cyclic factors
of $A$, with $M(0,b)$ a point. Distinct $A_i$ give nonisomorphic rings.
For any prescribed connectivity bound, the threshold for $b$ can be chosen so that every
member meets that bound.
\item The monomials of degree three are disjoint products of three
distinct variables. Over every field the pointed motivic spaces have
one common wedge of motivic spheres, together with the corresponding
Moore cofibres in a single bidegree. Inverting the product of the group
orders makes the stable motivic spectra isomorphic. Over every field
all positive-codimension ordinary Chow groups vanish.
\end{enumerate}
\end{theorem}

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,>=stealth,every node/.style={font=\small}]

\node (a) at (0,1) {$C_{b+1}=\mathbb Z$};\node (b) at (3.6,1) {$C_b=\mathbb Z$};\node (c) at (7.1,1) {$H_b=\mathbb Z/6$};
\draw[->] (a)--node[above]{$\times6$}(b);\draw[->] (b)--node[above]{quotient}(c);
\node at (3.55,0){$Y(\mathbb C)\simeq W\vee M(\mathbb Z/6,b),\qquad \dim W<b$};
\end{tikzpicture}
\caption{For the cyclic group of order six, one attaching degree is visible in the top two cellular groups of the Moore summand. The common lower wedge contributes nothing in degree $b$.}\label{fig:six}
\end{figure}

\begin{center}\small
\begin{tabularx}{\linewidth}{@{}lX@{}}\toprule
Question & Conclusion\\\midrule
What can the profinite completion miss? & Any prescribed finite abelian group in one homology degree, with the rest of the homotopy type fixed (Theorem~\ref{thm:groups}).\\
Which finite spaces occur? & A suspension of every finite connected complex is a homotopy retract. A second cubic with the same counts has complex points homotopy equivalent to a wedge of spheres (Corollary~\ref{cor:univ}).\\
Which maps occur? & Every stable map of finite spectra occurs on suspended retracts of a closed coordinate inclusion (Theorem~\ref{thm:maps}).\\\bottomrule
\end{tabularx}
\end{center}

\section{A cubic for a coordinate subspace arrangement}

Let $K$ be a simplicial complex on $[n]$ containing the singleton vertices.
For $x\in\A^n$ over a field the condition $\{i:x_i=0\}\in K$
defines the arrangement complement $U_K$. Over $\Z$, it is the union
of the principal opens where one of the monomials
$f_\sigma=\prod_{i\notin\sigma}x_i$ is invertible, for $\sigma$ a facet.
Let $Z_K$ be its closed complement with ideal generated by these monomials.

Compute the monomials by multiplication gates. For each gate with operands
$L,M$ among previous outputs or inputs introduce fresh variables $a,b,z$
and equations $a-L,\ b-M,\ ab-z$. Impose the final outputs as equations
and adjoin extra variables set to zero as desired. With $h$ new variables,
the resulting list $g=(g_1,\ldots,g_e)$ cuts out the graph of $Z_K$ in
$\A^{n+h}$. Include a redundant multiplication gate if necessary to make
the degree three. Put
\[
            Y_K=\Big\{\sum_{j=1}^e w_jg_j=1\Big\}.
\]
Additional zero equations allow $e$ to grow independently after matching
$h$. Over the open complement $V$ of the graph this is an affine bundle
of rank $e-1$. Indeed where $g_j$ is a unit its multiplier is uniquely
determined. In particular $Y_K$ is smooth over $\Z$ and is rational on
every geometric fibre. For large $h$ the omitted set has codimension at least
two. On a field fibre $\operatorname{Pic}(V)=0$ by regularity of affine
space and invariance of divisor classes under removal in codimension at
least two. Homotopy invariance for affine bundles gives
$\CH^i(Y_K)=\CH^i(V)$, and the localization sequence on affine space
shows that these groups vanish for $i>0$. Smoothness and vanishing of
the divisor class group give factoriality.

Replace each graph variable by its deviation from the prescribed value
at its gate, successively in the circuit order. This is a triangular
change of coordinates over $\Z$. In these coordinates the graph
equations are $t_1,\ldots,t_h$ up to sign, and every output has the
form $f_\sigma(x)+\sum_j t_jp_{\sigma j}(x,t)$. Invertible elementary
changes on multipliers remove the latter sum. Thus the row of equations
in the unit fibre may equally be taken to be $(t_1,\ldots,t_h,f_\sigma(x))$
with any redundant zero equations included. In particular
\[
 V=\A^{n+h}\setminus(Z_K\times0),\qquad
 B_K(q)=\sum_{\sigma\in K}(q-1)^{n-|\sigma|},\qquad
 \#Y_K(\F_q)=q^{e-1}\big(q^{n+h}-q^n+B_K(q)\big).
\tag{3}\label{count}
\]
The zero pattern gives the formula for $B_K$. On $t\ne0$, stratify by
the first nonzero $t_j$. On $t=0$, stratify by the zero pattern of $x$.
On either stratum some listed coordinate or output monomial is a unit,
so the bundle is trivial there. Equal face vectors and equal $n,h,e$
therefore give isomorphic strata over $\Z$. If $R$ is finite local with
residue field $\F_q$ and maximal ideal $\mathfrak m$, smoothness of
relative dimension $D=n+h+e-1$ gives
\[
            \#Y_K(R)=|\mathfrak m|^D\,\#Y_K(\F_q).
\]
Indeed lift successively through the powers of $\mathfrak m$. The
lifts over a square-zero step form a nonempty torsor under the tangent
space tensored with its kernel. The finite local product decomposition
gives the assertion for every finite commutative ring.

\begin{lemma}\label{lem:finite}
For complexes with the same face vector and the same $h,e$, the preceding
identification extends to a natural bijection on points of every local
commutative ring, with local homomorphisms. It is also natural on the
category of all finite commutative rings and all unital homomorphisms.
In particular the profinite completions of the two coordinate rings
with respect to all finite-index ideals are isomorphic as topological rings.
\end{lemma}
\begin{proof}
Use the transformed row $(t_1,\ldots,t_h,f_\sigma(x))$. If any $t_j$ is
a unit, take the first such $j$, retain $(t,x)$ and all free multipliers,
and solve for the multiplier at $j$ on each side. Otherwise let
$I=\{i:x_i\text{ is a nonunit}\}$. Since the ring is local, a solution
exists exactly when $I$ is a face. Fix a bijection between faces of the
same size and, for each matched pair $I,J$, a permutation of coordinates
taking $I$ to $J$. On this piece permute $x$, keep $t$, and choose once
on each side a facet containing the indicated face. Its output monomial
is a unit; solve for its multiplier. Identify the two lists of $e-1$
free multipliers by a fixed ordering. This is a bijection, with inverse
given by reversing the permutations. Local homomorphisms preserve the
unit and nonunit conditions and preserve all the arithmetic in the
formulas. Each map from a finite product of finite local rings to a
nonzero finite local ring factors through one factor by idempotents.
The map on that factor is local because its maximal ideal is nilpotent.
Taking products gives the claimed naturality (the zero ring has a
singleton point set).

For a ring $A$, maps into finite rings factor through finite quotients.
Applying the bijection to the compatible maps $A\to A/I$, for
finite-index $I$, gives a continuous map between the two profinite
completions. The inverse bijection gives its inverse by naturality.
The coordinate rings themselves are factorial: with $h\ge2$, inverting
$t_1$ in the straightened equation gives a Laurent polynomial ring over
$\Z$, and $t_1$ is prime because the quotient is again the affine
bundle over a nonempty open of an integral affine space. Nagata's
criterion applies.
\end{proof}

\section{Recovering the spaces and maps}

Write $K_I$ for the induced subcomplex on a nonempty set $I$ of vertices.
Suspensions below are pointed; one can equivalently use unreduced
suspension of the nonempty complexes, with a suspension pole as basepoint.
Write $S^{a,b}=S_s^{a-b}\wedge\G^{\wedge b}$ for the motivic sphere.

\begin{lemma}\label{lem:wedge}
If $h\ge1$, the complex points and the pointed unstable motivic space
over each field admit the following decompositions:
\[
\begin{split}
 Y_K(\C)&\simeq\bigvee_{\varnothing\ne I\subseteq[n]}
                  \Sigma^{2h+|I|+1}|K_I|,\\
 (Y_K,y)&\simeq\bigvee_{\varnothing\ne I\subseteq[n]}
             S^{2h+|I|+1,h+|I|}\wedge |K_I|.
\end{split}\tag{4}\label{split}
\]
In the second line $|K_I|$ denotes its constant simplicial homotopy type.
The summands are natural for inclusions on a fixed vertex set and common
gate coordinates.
\end{lemma}
\begin{proof}
Projecting the affine bundle identifies $Y_K$ with $V$ in homotopy.
Choose as a basepoint the open point with $t_1=1$, with its corresponding
section. Cover $V$ by $U_K\times\A^h$ and $\A^n\times(\A^h-0)$.
Zariski descent identifies the homotopy pushout with the join
$U_K*(\A^h-0)$. Choosing the all-ones point of $U_K$ gives the reduced
join model. Since $\A^h-0\simeq S^{2h-1,h}$, we obtain
$V\simeq S^{2h,h}\wedge U_K$. Over $\C$ this is $\Sigma^{2h}U_K(\C)$.

The open cover indexed by faces of $K$ identifies $U_K$ with the
polyhedral product $(\A^1,\G)^K$: the member for $\sigma$ is the product
with factor $\A^1$ in $\sigma$ and $\G$ elsewhere, and intersections
correspond to intersections of faces. Hornslien also gives affine models for
these complements \cite[\S6]{Horn}. For the all-field assertion apply his
abstract suspension splitting \cite[Corollary 4.6]{Horn} in the cartesian
closed motivic category with small colimits: the pointed factor $\A^1$
is contractible and its subspace is $\G$. This gives, after one simplicial
suspension, the summands
$S^{|I|+2,|I|}\wedge |K_I|$. For complex points the corresponding
identification is due to Buchstaber--Panov and the natural suspension
splitting to Bahri--Bendersky--Cohen--Gitler \cite{BP,BBCG}.
Smashing with the remaining sphere proves~\eqref{split}. Contractible
simplex summands may always be omitted.
\end{proof}

\begin{corollary}\label{cor:univ}
For every finite connected complex $T$, there are two cubics with the same
strata and counts as in Theorem~\ref{thm:main}, one having a suspension of
$T$ as a homotopy retract of its complex points and the other homotopy
equivalent to a wedge of spheres. The suspensions may be arbitrarily high.
Degree three is the least uniform degree over $\C$.
\end{corollary}
\begin{proof}
Choose a finite simplicial model $K$ for $T$ and take $I=[n]$ in
\eqref{split}. Choose a shifted complex $L$ with the same face vector,
which exists by combinatorial shifting \cite{BK}. Each $L_I$ is shifted.
For completeness let $v$ be its least vertex. Every face avoiding $v$
whose union with $v$ is absent is maximal: a larger face would, by
shifting one of its additional vertices to $v$, contain that missing
union. All proper faces of such a maximal face belong to the star of $v$
by shifting. Collapsing this contractible star thus exhibits a wedge of
spheres (including possible zero-spheres). Apply~\eqref{split} and pad
both circuits to common $h,e$. For minimality take $T=\mathbb{RP}^2$.
A smooth complex affine quadric has torsion-free integral homology:
a linear variable can be eliminated, or completion of squares gives an
affine factor times a smooth quadric homotopy equivalent to a sphere
(in rank one a zero-sphere). A linear hypersurface is contractible.
\end{proof}

\begin{theorem}\label{thm:maps}
For every map of finite connected pointed CW complexes, some common
suspension of the map occurs on wedge summands of a closed coordinate
inclusion of smooth rational factorial affine cubics over $\Z$, on complex
points. Consequently every stable map of finite CW spectra is realized
in this sense after common suspension.
\end{theorem}
\begin{proof}
Simplicial approximation and the triangulated mapping cylinder replace
the map by an inclusion $K\subseteq L$ up to homotopy equivalences.
Basepoints can be chosen as vertices. Both complexes can use precisely
the same vertex set: enlarge $K$ by a forest attaching unused vertices
of $L$ successively to the previous complex. Since $L$ is connected,
this is possible, and the enlarged complex retracts to $K$ relative to $K$.
Compute the monomials of \emph{all} faces of $L$ in one circuit, with the
same graph equations for both cubics. Impose the output equations for
the faces of $K$ or $L$, respectively. Including every face generates
the same ideal as including the facets. Setting the multipliers of
the additional $L$-outputs to zero embeds $Y_K$ as a closed coordinate
section of $Y_L$. Projection covers $U_K\hookrightarrow U_L$ after the
common stabilization. Naturality in Lemma~\ref{lem:wedge} identifies
the full-vertex summand map with the indicated suspension of
$|K|\hookrightarrow |L|$. For the stable assertion, suspend finite cell
spectra until their finitely many cells and attaching maps are realized
by finite connected CW complexes; the definition of stable maps between
finite complexes gives an unstable representative after further common
suspension. The retractions in this assertion are homotopy retractions
of the realizations. In the motivic decomposition over each field the same closed
inclusion restricts on the full-vertex summands to the constant simplicial map smashed
with the common sphere in~\eqref{split}.
\end{proof}

\par\Needspace{8\baselineskip}
\begin{question}[The whole complex homotopy type]\label{q:wedge}
If the finite connected complexes $T_i$ have the same Euler
characteristic, can one find a common $b$ and smooth rational
factorial affine cubics over $\Z$ with isomorphic profinite
coordinate rings and $Y_i(\C)\simeq\Sigma^b T_i$? In
Theorem~\ref{th:euler} the common wedge can be separated by
an arbitrarily large dimension gap. Eliminating it would prescribe
the entire homotopy type, including the case in which one member
is contractible.
\end{question}

\section{A single prescribed Moore summand}

We give a finite simplicial model for $M(\Z/m,1)$ in which every proper
induced subcomplex collapses to a graph. Begin with a circle on vertices
$b_0,b_1,b_2$, a second circle on $t_0,\ldots,t_{3m-1}$, and a new
vertex $a$. The facets are
\[
 \{b_j,b_{j+1},t_{j+1}\},\qquad
 \{b_j,t_j,t_{j+1}\},\qquad
 \{a,t_j,t_{j+1}\}\qquad(0\le j<3m),
\]
where bottom indices are read modulo $3$ and upper indices modulo $3m$.
The first two triangles in each group triangulate the mapping cylinder
of the degree-$m$ covering; the last caps its upper boundary. This proves
that the resulting complex has the required homotopy type. Its triangular
facets form a connected dual graph even if adjacency across the bottom
circle is disallowed. Indeed the cap triangles form a cycle, every
middle triangle touches a cap triangle, and each first triangle touches
a middle triangle. Every edge used for this adjacency belongs to exactly
two triangles. Thus any proper collection of triangles can be peeled
by elementary collapses across free edges until only a graph remains.

Make the $1$-skeleton complete. Whenever two nonadjacent vertices have
a common neighbour, adjoin the missing edge and the triangle through
that neighbour. Each such move is an elementary expansion. A connected
graph which is not complete always has a missing edge of this kind.
Call the final complex $K$ and write $n=3m+4$. All original vertices
lie in old triangles. In every proper induced subcomplex some old triangle
is therefore missing. Reverse the expansions in order, collapsing each
new triangle present across its paired edge. If the triangle is absent,
its remaining edge belongs to no earlier triangle. The peeling argument
now collapses the old triangles as well. Each nonempty induced subcomplex
remains connected because its original induced $1$-skeleton in $K$ is
complete and collapses preserve connectivity.

Euler characteristic gives $f_2(K)=\binom{n-1}{2}$, since $\chi(K)=1$.
Let $L$ be the cone on the complete graph on $n-1$ vertices. Its face
vector equals that of $K$. Each induced subcomplex of $L$ is contractible
or a connected graph. For $s<n$, both families of proper restrictions
have only one possible nonzero reduced Betti number, in degree one.
For either family its sum over $|I|=s$ equals
\[
   \binom ns\binom{s-1}{2}
      -\binom{n-3}{s-3} f_2(K)\qquad(1\le s<n).
\tag{5}\label{betti}
\]
Indeed $1-\chi(K_I)=1-s+\binom{s}{2}-f_2(K_I)$, and each triangle
occurs in exactly $\binom{n-3}{s-3}$ of these restrictions.
Out-of-range binomial coefficients are zero.
In~\eqref{split} all proper-subset summands therefore assemble into the
same wedge of spheres in the same bidegrees. The term for the full set
is contractible for $L$, and for $K$ is the smash of $M(\Z/m,1)$ with
$S^{2h+n+1,h+n}$. In particular the homological degree in
Theorem~\ref{thm:main} is $b=2h+n+2$. Over a field, the cofiber is that
of the $m$-fold sum map of the simplicial suspension sphere in this
bidegree. Stabilization makes it the cofiber of $m$ times the identity;
it vanishes on inversion of $m$. The remaining assertions for the cyclic case of
Theorem~\ref{thm:main} follow from~\eqref{count}, Lemma~\ref{lem:finite}
and arbitrary padding.

\subsection{Arbitrary finite abelian groups in one degree}
\begin{proof}[Proof of Theorem~\ref{thm:main}]
Write $A=\bigoplus_{j=1}^r\Z/m_j$, allowing factors of order one.
Use the triangular mapping-cylinder cores above for $m_j>1$ and a filled
triangle for $m_j=1$. Every vertex lies on a triangle and the dual graph
using only edges of triangle degree two is connected. Thus every proper
subcollection of triangles peels to a graph.

First enlarge each core to the same arbitrarily large vertex count $N$
while keeping its graph degree bounded independently of $N$. Stellarly
subdivide a face $(a,b,c)$ at $d$, continue in $(b,c,d)$ and keep
dropping the oldest vertex at each step. Every vertex participates in at
most three subdivisions. The three new triangles are connected by
internal edges of degree two, and the old dual adjacencies are preserved.
The peeling property persists.

Choose a root $o$ in each core and complete the star on all vertices
by elementary expansions. Whenever $ou,uv$ are present and $ov$ is
missing, adjoin $ov$ and $ouv$. Connectivity permits continuation until
every spoke is present. No edge between nonroot vertices was added.
All proper vertex restrictions of each expanded core have the
homotopy type of a graph: starting with the old restriction, each
expansion restricts to an elementary expansion, the adjunction of a
single edge, or the identity. A restriction missing a vertex omitted
an original triangle and hence began with the homotopy type of a graph.

Identify the roots at $o$. To make the nonroot graphs edge-disjoint,
pack them successively by relabelling. Here is the switching argument
of Sauer--Spencer \cite{SS}. If $G$ is the incoming graph and $H$
the union already placed, minimize $|E(G)\cap E(H)|$. For a common
edge $uv$ choose
\[
 x\notin\{u,v\}\cup N_H(N_G(u))\cup N_G(N_H(u)).
\]
At most $2+2\Delta(G)\Delta(H)\le 2+2rD^2$ vertices are excluded,
where $D$ bounds the nonroot degrees. Choose $N-1$ larger than this
bound. Swapping $u,x$ in $G$ preserves $ux$, loses the overlap at
$uv$ and creates no new one, a contradiction.

The cores in their union now intersect exactly in their common
spanning star. Contracting that tree gives a wedge of the individual
cores with their trees contracted, so the union is homotopy equivalent
to the wedge of the given Moore spaces. Consider a proper vertex
restriction $I$. When $o\in I$ the cores intersect in the contractible
restricted star and the same contraction gives a wedge of graph homotopy
types. When $o\notin I$ their restrictions meet only in the discrete
set $I$. A homotopy pushout of graphs along a finite discrete set has
the homotopy type of a graph, as seen by inserting an interval for each
identified point. Since the simplicial inclusions are cofibrations this
computes the union. Complete its $1$-skeleton by elementary expansions.
On each proper restriction these add only elementary expansions or
single edges, so every resulting nonempty proper restriction has the
homotopy type of a connected graph. The full complex still has
$H_1=A$ and $H_2=0$ and is homotopy equivalent to the wedge of the
original cores.

Euler characteristic gives precisely $\binom{N-1}{2}$ triangles. The
cone on the complete graph on $N-1$ vertices therefore has the same
face vector. The proper-support sphere multiplicities coincide by
\eqref{betti}; the full-support term of the cone is contractible.
The entire difference on complex points is one
$M(A,2h+N+2)=\bigvee_{m_j>1}M(\Z/m_j,2h+N+2)$, with the same
Moore cofibres in the corresponding single motivic bidegree.
In that homological degree the two groups are precisely $A$ and zero.
For a finite list of groups choose the same sufficiently large $N$
and the same circuit padding for all members. To prescribe every
sufficiently large degree, use two consecutive admissible values of
$N$ and increase $h$ freely for each parity.

An isomorphism of unital rings would induce an isomorphism on complex
points and their integral homology.
\end{proof}

\begin{proposition}\label{prop:fixed}
For a fixed profinite coordinate ring, the nonempty smooth
equidimensional hypersurfaces over $\Z$ of degree at most three
with a point over some finite field have only finitely many complex
homotopy types.
\end{proposition}
\begin{proof}
Choose a finite field with
a point. For every scheme with the given completion, its dimension $D$
relative to $\Z$ is determined by the same ratio
\[
 \#Y(\F_q[\epsilon]/(\epsilon^2))/\#Y(\F_q)=q^D .
\]
The embedding dimension of its given hypersurface presentation is now
$D+1$. In that fixed number of variables the complex polynomials of degree
at most three form one finite-dimensional coefficient space. Hardt's
semialgebraic triviality theorem applied to the projection of the zero
locus of the universal polynomial, with real and imaginary parts as real
coordinates, gives only finitely many semialgebraic homeomorphism types
of fibres \cite{Hardt}.

\end{proof}

\begin{proposition}[Integral interpolation]\label{prop:interpolation}
Let $K$ be a finite $d$-dimensional complex ($d\ge1$), properly colored
by $d+1$ colors, and sample the characteristic vectors of its top
simplices. For any abelian group $G$, the obstruction to extending a
labeling of these records by a degree-$d$ Boolean polynomial is precisely
its cohomology class in the top possible degree of the cubic:
\[
   G^{f_d(K)}/\operatorname{im} E_d
     \ \cong\ H^d(K;G)
     \ \cong\ \widetilde H^{\,2h+n+d+1}(Y_K(\C);G).
\]
Here $E_d$ evaluates all squarefree monomials of degree at most $d$ with
coefficients in $G$.
\end{proposition}
\begin{proof}
Orient each simplex by the order of its colors.
A monomial on a face of size $d$ is the corresponding coboundary column,
up to the sign of its missing color. On the top simplices a monomial of
smaller degree is a sum of such columns, obtained by fixing $d$ colors
including its own and extending within those colors. This proves the
first isomorphism. In~\eqref{split}, every proper $I$ would have to
contribute above degree $d$ to reach the displayed group, so only the
full vertex set remains. Thus the class of an individual labeling
survives both identifications, with the same coefficient group.
\end{proof}

\section{Two equations with numerical homotopy types}

Take the six-vertex triangulation of $\mathbb{RP}^2$ with facets
\[
 123,\ 124,\ 135,\ 146,\ 156,\ 236,\ 245,\ 256,\ 345,\ 346 .
\]
Every vertex link is a circle of length five; the closed connected
surface has Euler characteristic one. Take for $L$ the cone from vertex
$1$ over the complete graph on $2,\ldots,6$. Both complexes have six
vertices, fifteen edges and ten triangles. The triangles of every
proper restriction of the surface can be peeled, using its connected
dual graph. To write the two equations, for the complement $\{i,j,k\}$
of each facet introduce $a,b,c,z$ and append the five entries
\[
                     a-x_i,\quad b-x_j,\quad c-x_k,\quad ab-z,\quad zc.
\]
Use fresh letters for every group and form the unit fibre with fifty
multipliers. Here $h=40$, $e=50$ and both cubics in $\A^{96}_\Z$ have
relative dimension $95$. For the cone the graph on each $s$-set avoiding
vertex $1$ has first Betti number $\binom{s-1}{2}$.
Equation~\eqref{betti} and Lemma~\ref{lem:wedge} give
\[
 \begin{split}
 W&=(\bigvee^{10}S^{85})\vee(\bigvee^{15}S^{86})\vee(\bigvee^6 S^{87}),\\
 Y_0(\C)&\simeq W,\qquad Y_2(\C)\simeq W\vee M(\Z/2,88).
 \end{split}
\]
In the last summand the mod-two Bockstein $\mathrm{Sq}^1$ from degree
$88$ to $89$ is nonzero. The common finite-field counting polynomial is
\[
 q^{49}\!\left(q^{46}-q^6+(q-1)^6+6(q-1)^5+15(q-1)^4+10(q-1)^3\right).
\]
This simplifies to $q^{95}-10q^{52}+15q^{51}-6q^{50}$. These exponents belong to the
displayed equations; no dimension
minimality is asserted. The proof gives the same wedge and the same
single Moore difference at any greater common stabilization.

\section{Real forms and fixed-point Euler characteristics}
We now keep the complex variety itself fixed. The first construction
places a second copy below the prescribed summand to compensate for
its Euler characteristic.

\begin{theorem}\label{th:forms}
Let $T_1,\ldots,T_l$ be connected finite pointed CW complexes, let $g\ge1$, and let $m$ be any positive odd integer. There are smooth factorial affine cubic hypersurfaces $Y_a/\Z$ with pairwise isomorphic profinite coordinate rings and pairwise isomorphic base changes to $\Q(i)$ such that
\[
 Y_a(\R)\simeq W\vee\Sigma^b T_a\vee\Sigma^{b+m}T_a,
 \qquad \dim W\le b-g .
\]
One can take $b$ arbitrarily large. All geometric fibres are rational and factorial, and the degree-three terms can be disjoint squarefree monomials. For prescribed $N\ge2$ all models can be affine space compatibly modulo every $N^j$. In particular, if $m>g+\max\dim T_a$, only the last summand contributes in the entire range starting in degree $b+m$.
\end{theorem}
If a common lower wedge summand is required below a \emph{single} copy $\Sigma^b T_a$ of each input, equality of the Euler characteristics is necessary for such smooth equidimensional integral models. The corresponding complex realization theorem with equal Euler characteristic and a common completion is Theorem~\ref{th:euler}. Here the complex algebraic variety itself is fixed. For example, for any finite list of finitely generated abelian groups $A_a$, take Moore spaces of a common dimension $e\ge2$ (using spheres for the free factors). Then $H_{b+m+e}(Y_a(\R);\Z)=A_a$ in a single common degree, on real forms of the same algebraic cubic at one profinite completion, when $m$ is sufficiently large. The common complex variety depends on the finite list. Infinite families of distinct real forms of one smooth rational affine variety were previously constructed by Dubouloz, Freudenburg and Moser-Jauslin and by Bot \cite{DFM,Bot}.

\begin{center}\small\begin{tabularx}{\linewidth}{@{}lX@{}}\toprule
Arithmetic data fixed & Homotopy that can be prescribed\\\midrule
One $\Q(i)$-cubic and one profinite ring & Every finite list in two separated ranges of the real loci (Theorem~\ref{th:forms}).\\
Twisted counts for all $g\in G$ & All equivariant summands with equal cyclic fixed Euler characteristics (Theorem~\ref{th:G}).\\
Profinite ring with a finite group action & All subgroup marks classify the summands, including joint actions with conjugation (Theorem~\ref{eq:profinite} and Corollary~\ref{eq:joint}).\\
Profinite ring and intrinsic conjugation & Both Euler characteristics, of the underlying space and its fixed space, classify prescribed equivariant summands (Theorem~\ref{th:conj}).\\\bottomrule\end{tabularx}\end{center}

\section{Finite groups and point counts}
A representation sphere $S^B$ is the one-point compactification of a real representation $B$. All equivariant homotopy equivalences below induce homotopy equivalences on every subgroup-fixed space. For a finite group $G$, let $T_1,\ldots,T_l$ be based finite simplicial $G$-complexes with fixed basepoints. Finite pointed $G$-CW types can equivalently be used: proceed over their cells $G/H\times D^j$ by replacing each attaching map in the $H$-fixed space by a simplicial approximation and using mapping cylinders. A barycentric subdivision makes all fixed spaces simplicial. Equivariant mapping cylinders of the finitely many maps and their translates give finite simplicial models, up to equivariant homotopy.

For a $G$-scheme over $\Z$, write $F_q$ for coordinatewise $q$th power on geometric points above $\F_q$. Its $g$-twisted count is $\#\Fix(gF_q)$, the number of points of the finite-field form with that descent datum \cite[\S9]{BFP}. We also use the $g$-twisted counts on $Y^H$ for $H\le G$ and $g\in N_G(H)$.
\begin{theorem}\label{th:G}
The following are equivalent:
\begin{enumerate}
\item $\chi(T_a^{\langle g\rangle})$ is independent of $a$ for each $g\in G$.
\item There are smooth factorial affine cubics over $\Z$ with algebraic $G$-actions having identical $g$-twisted counts for all finite fields and all $g\in G$, with
\[
                  Y_a(\C)\simeq_G W\vee(S^B\wedge T_a)
\]
for a common finite based $G$-CW type $W$ and real representation $B$. All geometric fibres are rational and factorial.
\end{enumerate}
The gap $\dim W^H\le\dim B^H-g_0$ can be required simultaneously for every $H\le G$ and prescribed $g_0$. If the counts in (2) are also required to agree on all $Y_a^H$ with all their normalizer twists, condition (1) is replaced by equality of $\chi(T_a^H)$ for all subgroups $H$. In either version the cubics can be affine space modulo all powers of any prescribed integer.
\end{theorem}

\begin{figure}[htbp]
\centering
{\renewcommand{\arraystretch}{1.22}\begin{tabular}{@{}lccc@{}}\toprule Finite $G$-set, $G=C_2\times C_2$ & $1$ & each subgroup of order $2$ & $G$\\\midrule
$G/1\ \sqcup\ 2(G/G)$ & $6$ & $2$ & $2$\\
$\coprod_{|H|=2}G/H$ & $6$ & $2$ & $0$\\\bottomrule\end{tabular}}
\caption{The entries count fixed points. Each order-two subgroup fixes its own two cosets on the second row and no cosets of the other two subgroups. The cyclic marks agree while the mark at $G$ separates the two sets. Adding the same disjoint basepoint preserves the distinction.}\label{fig:marks}
\end{figure}

\paragraph{Necessity.}
For each $u\in G$ the alternating compact-support $\ell$-adic cohomology of the generic geometric fibre has the continuous trace function $\sigma\mapsto\sum_j(-1)^j\operatorname{Tr}(u\sigma\mid H_c^j)$ on the absolute Galois group of $\Q$. After discarding finitely many primes, constructibility and base change identify its values on Frobenius with the twisted counts, with the conventional matching of arithmetic or geometric Frobenius and inverse automorphisms. The trace formula on the twists gives this identity. Taking every group element and using Chebotarev density thus gives equality of these traces at $\sigma=1$. By comparison the result is the alternating trace of $u$ on the complex compactly supported cohomology. For a finite-order action this equals $\chi_c(Y_a(\C)^{u})$: equivariantly triangulate a compact semialgebraic model relative to its boundary and subdivide so every setwise fixed simplex is pointwise fixed. Taking the alternating trace on relative chains proves the formula. For complex algebraic sets $\chi_c=\chi$; for the smooth fixed loci here this follows directly from Poincar\'e duality in even real dimension. Taking $\langle u\rangle$-fixed points of the displayed wedge cancels the common term and gives the first assertion. Applying the argument at the identity to each fixed scheme gives necessity for all subgroup marks.

\section{The signs in the Burnside ring}
For a finite group $L$ the Burnside ring $A(L)$ is the Grothendieck ring of finite $L$-sets. The mark at $H\le L$ counts the $H$-fixed points and the marks jointly detect its elements (order subgroups by decreasing order and use the orbit basis). For a finite $L$-set $U$, put
\[
 e_L(U)=\widetilde\chi_L(S^{\R[U]})\in A(L).
\]
Take alternating orbit sums of cells relative to the basepoint, using an equivariant triangulation without inversions. At $H$ its mark is $(-1)^{|U/H|}$ since $(\R[U])^H$ has dimension $|U/H|$. For $U=\varnothing$ the element is $1$.

Choose simplicial models $K_i$ on one finite $G$-set of vertices $V$. Extra vertex orbits can be attached by pendant edges to the fixed basepoint. One can therefore use the same orbit counts of all types. For $S\subseteq V$ write $G_S$ for its setwise stabilizer and $K|_S$ for its restriction. Put
\[
                    D_S(K)=(K|_S)*\Delta(V\setminus S).
\]
Choose actual $G_S$-sets $P_S,N_S$ whose difference is $e_{G_S}(V\setminus S)$, transporting choices on each $G$-orbit of subsets. When $S=V$ take one positive point and no negative points. For each output $a$ and subset $S$, use $P_S$ copies of $D_S(K_a)$ and $N_S$ copies of $D_S(K_i)$ for each $i\ne a$. Together these are a finite $G$-set of labelled positions $\Lambda$ of the same permutation type for every $a$; identify the underlying position sets by relabelling the input indices at each sign.
\begin{lemma}\label{lem:cancel}
For each proper $J\subsetneq V$, the coefficient sets in list $a$ of $K_i|_J$, over positions with $J\subseteq S$, are independent of $a$ up to $G_J$-set isomorphism. At $J=V$ just $K_a$ remains.
\end{lemma}
\begin{proof}
At any $H\le G_J$ the difference between positive and negative multiplicities is
\[
 \sum_{J\subseteq S\subseteq V,\ HS=S}(-1)^{|(V\setminus S)/H|}=0.
\]
It is the alternating sum over the subsets of the nonempty orbit set $(V\setminus J)/H$. Thus the actual positive and negative coefficient sets have the same marks. The case $J=V$ follows from our choice there.
\end{proof}

\section{A single equivariant cubic}
Choose a block size $k\ge2$ and give each vertex $k$ coordinates. For a complex $D$ on $V$ let $U_D\subset\A^{kV}$ be the open where the vertices whose entire block vanishes form a face of $D$. Its closed complement $Z_D$ is defined by the facet monomials obtained by taking one coordinate from every block outside a facet. In the affine space with extra coordinates $t_\lambda$ for $\lambda\in\Lambda$, place $Z_{D_\lambda}$ above the standard basis vector $e_\lambda$. Their disjoint union $Z$ is $G$-stable. For instance equations for the selector points are $t_i^2-t_i$, $t_it_j$ for $i\ne j$, and $\sum t_i-1$; at each point add its facet equations multiplied by $t_i$.

Compute the row of equations by integral multiplication and affine gates as in Section~\ref{euler:cubic}. For each product of affine operands $L,M$ take fresh variables $u,v,z$ and the equations $u-L,v-M,uv-z$. Use an entire freely indexed $G$-orbit of translated circuits for each generator orbit, allowing redundant outputs. Thus $G$ permutes the gate variables and rows. Pad gate counts by zero coordinates with their equations, in copies of the regular permutation set, and pad row counts by identically zero equations so all representations agree across the lists. Equivalently use the union of all lists of circuits in each construction, retaining their gate equations but setting unwanted outputs identically zero. Add one trivial coordinate $s$ and one entry $Ns-1$, where $N$ is divisible by $2|G|$ and by any requested integer. For the resulting row $f$ take
\[
                            Y=\{\langle w,f\rangle=1\}.
\]
The action on the multipliers is dual to that on the equations. Each cubic monomial uses the multiplier and the two variables of a single separate multiplication gate. Straightening each triple of gate variables to its errors gives an equivariant triangular polynomial automorphism. In these coordinates the zero scheme, over $\Z[1/N]$, is $Z$ at zero in the error space with the single additional translated coordinate $s-1/N$. Projection to its open complement is a locally trivial affine bundle, obtained by solving for one multiplier wherever an entry is invertible. Consequently the hypersurface is smooth over $\Z$; the affine charts give rational geometric fibres, and localization from affine space followed by affine-bundle invariance gives zero positive-codimension Chow groups on the total scheme and field fibres. On these regular integral schemes this proves factoriality. At primes dividing $N$ the row $Ns-1$ is a unit modulo every power of that prime, giving compatible affine-space models. The same reasoning applies modulo powers of the prescribed integer.

\paragraph{Counting the fibres.}
At $p\nmid N$ put $H\le G$ and $u\in N_G(H)$, and let $L=\langle H,u\rangle$. The $uF_q$-fixed points of the $H$-fixed ambient parameter and gate-error representations form finite vector spaces of cardinality $q^{\dim(-)^H}$, by finite-field descent. Over the $H$-fixed open their multiplier solutions give $q^{\dim(w)^H-1}$ choices: averaging over $H$ makes the nonzero functional surjective on the fixed space, and descent gives the affine fibre over $\F_q$. All these powers are common. Thus only the omitted centres at $L$-fixed positions matter.

For an $L$-orbit $O$ of vertices let $Q_O=q^{k|O/H|}$. On that orbit the tuples fixed by $H$ and $uF_q$ have $Q_O$ possibilities, one of which has its block zero. Indeed $u$ acts transitively on the $H$-orbits in $O$, so one vector over $\F_{q^{|O/H|}}$ determines the tuple. To take the signed sum of the cardinalities of $U_{D_S(K)}$, first sum over $L$-invariant faces $A$ of $K$ that are the zero vertices within $S$. For each orbit outside $A$, inclusion in $S$ contributes $Q_O-1$ (nonzero) and exclusion contributes $-Q_O$ (unrestricted and carrying its sign). The sum is $-1$. The total signed count is therefore
\[
         (-1)^{|V/L|}\sum_{A\in K,\ LA=A}(-1)^{|A/L|}
            =(-1)^{|V/L|}(1-\chi(|K|^L)).
\]
For the last identity the $L$-invariant faces give the faces of the orbit complex on $V/L$ whose realization is $|K|^L$ in barycentric coordinates. Nonzero faces count by their number of orbits. The full ambient cardinality at the selector positions is common, so equality of these signed open counts also matches the omitted closed counts. For $H=1$ one needs only cyclic subgroups. All subgroup marks give all the other comparisons. At $p\mid N$ the construction is an affine permutation representation, with the same action in each list; this also proves the fixed-scheme count there without any averaging.

\section{A splitting on every fixed space}
We keep the commuting action of ordinary complex conjugation $c$ on complex points. Put $\Gamma=G\times\langle c\rangle$, let $\rho=1\oplus\mathrm{sgn}$ be the real representation of $\langle c\rangle$ underlying a complex coordinate, and inflate the $G$-action of $K_i$ to $\Gamma$. Let $E$ be the real representation underlying the combined complex selector, gate-error and translated extra-coordinate spaces. More gate padding can add arbitrarily many real regular representations of $\Gamma$ to $E$.

\begin{lemma}\label{lem:equivariant-split}
After such padding there is a pointed $\Gamma$-homotopy equivalence from $Y_a(\C)$ to the wedge, over the used positions $(i,S,\lambda)$ and nonempty subsets $J\subseteq S$, of
\[
         S^{\,E+(k\rho-1)\otimes\R[J]}\wedge |K_i|_{J}^{\diamond}.
         \tag{6}\label{eq:equivariant}
\]
Here $|K_i|_{J}^{\diamond}$ denotes the unreduced suspension of the realization of the induced complex $K_i|_J$. The suspension is based at a pole. The summands are permuted; the displayed representation on each term is restricted to its stabilizer.
\end{lemma}
\begin{proof}
The multiplier affine bundle contracts equivariantly over its base: in the complex permutation coordinates choose the continuous section $w=\overline f/\|f\|^2$. The complement of the graph of the centre equations is therefore sufficient. If $V_0$ is the complement before adding the error coordinates and translated coordinate, its intersection cover by $V_0$ times the whole error space and the whole parameter space times its punctured error space gives the join with that punctured vector space. Equivariant homotopy pushout and radial contraction give a smash suspension of $V_0$ by the entire error representation. The distinguished points can be taken fixed, with all vertex blocks nonzero. In the selector space, disjoint invariantly permuted balls about the positions give by excision the wedge decomposition of the homotopy cofiber of $V_0$ in the parameter space. The parameter space is contractible, hence this cofiber is the reduced suspension of $V_0$. At each position its contribution is the smash product of the selector representation sphere with the cofiber of $U_D$ in the vertex space, namely $\Sigma U_D$. These cofiber identifications follow from the two product opens covering the complement at that position. Equivalently use the quotient by the open complement in homotopy pushouts throughout. One trivial suspension is already available in the error representation. We obtain the equivariant wedge of $S^E\wedge U_D$.

The space $U_D$ has the polyhedral-product homotopy type with one pair $(D^{k\rho}, S(k\rho))$ per vertex. Cover by the facet products and radially replace each nonzero block by its sphere; the usual comparison of homotopy colimits with the disk/sphere and vector/punctured-vector pairs is natural under permutations and conjugation. It is an equivalence on all subgroup-fixed points by applying the same cover using invariant unions of faces, or by observing that fixed tuples on each orbit are determined by one block in its stabilizer-fixed disk. The unit sphere $S(k\rho)$, based at a fixed unit vector, is the representation sphere $S^{k\rho-1}$ by stereographic projection.

Here are details ensuring a simultaneous splitting on fixed points. For each nonempty $J\subseteq V$, project to its coordinates and quotient by tuples with a basepoint coordinate, obtaining the polyhedral smash product on $D|_J$. Suspend by a representation containing the permutation module on all nonempty subsets of $V$. Around its basis points take small disjoint balls, permuted by the group. On the ball for $J$, pinch the sphere to that sphere and use the projection just described; collapse the common outside to the wedge point. For each subgroup $H\le\Gamma$, only $H$-invariant $J$ survive on fixed points. The disjoint balls intersect the fixed subspace in ordinary balls around the invariant centres. The fixed product is the ordinary polyhedral product on the orbit complex with a pair for each $H$-orbit, given by the fixed pair of a vertex stabilizer. The fixed smash terms have the analogous form, since any nonbasepoint tuple in a smash has a unique tuple representative. The pinched projections give the usual suspension splitting of this product \cite{BBCG}. Directly, filter by the number of nonbasepoint orbit coordinates. Its successive cofibers are precisely the wedges of the polyhedral smash terms of that size, and the projections on the corresponding graded pieces have identity diagonal and zero off diagonal. After suspending at least twice this proves a homotopy equivalence by homology and simple connectivity. Equivariant decompositions under vertex permutations are also studied in \cite{FG}. The finite-group Whitehead theorem now gives the asserted equivariant equivalence. Our regular-representation padding permits this suspension within $E$.

For the remaining smash term replace each pair by the reduced based cone on $S^{k\rho-1}$ and its base. Collapsing the radial segment from the invariant basepoint to the centre of the disk gives this replacement and is a homotopy equivalence on each fixed pair. The cone parameters form the union of coordinate cubes $[0,1]^\sigma$ for $\sigma\in D|_J$, with the outer boundary $\max t_j=1$ collapsed. That boundary identifies equivariantly with $|D|_J$ by normalizing the coordinate sum; the whole union is its cone. The quotient is its unreduced suspension. The remaining smash of the $J$ vertex spheres is $S^{(k\rho-1)\otimes\R[J]}$. For $J$ meeting $V\setminus S$ the induced complex has a simplex join factor whose barycentre is fixed by its stabilizer, so its suspended realization is equivariantly contractible. This gives \eqref{eq:equivariant}.
\end{proof}

Lemma~\ref{lem:cancel}, applied at the stabilizer of each $J$, identifies the entire wedge of proper terms across the lists. Denote it by $W$. Since $T_a$ has a fixed basepoint, its unreduced suspension is equivariantly equivalent to its reduced suspension (collapse the segment on that point). The full term is $S^B\wedge T_a$ with
\[
                      B= E+(k\rho-1)\otimes\R[V]+1 .
\]
For a subgroup $H\le\Gamma$ a proper surviving $H$-invariant $J$ omits at least one $H$-orbit. Each omitted orbit costs at least $k-1$ fixed real dimensions: its contribution is the fixed subspace of $k\rho-1$ at a vertex stabilizer, which contains $k-1$ trivial directions. If the inputs have dimension at most $d$, all proper terms have fixed CW dimensions at most $\dim B^H-(k-1)+d$. Choose $k-1\ge g_0+d$. This completes the proof of Theorem~\ref{th:G}.

For $G=C_2\times C_2$, the virtual $G$-set $[G/1]+2[G/G]-\sum_{|H|=2}[G/H]$ has zero cyclic marks and mark $2$ at $G$. This is the classical Klein four Brauer relation \cite{BD}. Take the two actual sets on its two sides, add disjoint basepoints and suspend by an ordinary circle to make the inputs connected. The resulting cubics have identical twisted point counts for every element and every finite field, although the Euler characteristics of their common-group fixed loci differ by two in absolute value. More generally the construction realizes every Brauer relation this way. Thus the loss of the noncyclic marks occurs among smooth rational cubics.

\begin{corollary}\label{cor:characters}
Let $I$ be a pointed equivariant homotopy invariant on finite based $G$-complexes, additive under wedges with values in an abelian group. Suppose smashing with each representation sphere acts by an automorphism of its values. If $I(Y(\C))$ is determined on these cubics by their twisted counts, then $I$ factors through the reduced equivariant Euler characteristic in the image of $A(G)\to R_{\Q}(G)$. With counts on every subgroup-fixed scheme the corresponding factorization is through $A(G)$.
\end{corollary}
\begin{proof}
Equality of the indicated classes is equality of all cyclic marks in the first case and of all subgroup marks in the second. Apply Theorem~\ref{th:G}, cancel $I(W)$, and invert the suspension action. Every element of $A(G)$ is realized as a reduced Euler characteristic by wedges of $G/H_+\wedge S^e$ with $e=1,2$. Wedge additivity makes the resulting function on the image a homomorphism.
\end{proof}

\subsection{Profinite rings with their group actions}

\begin{theorem}[Equivariant profinite classification]\label{eq:profinite}
For the prescribed summands of Theorem~\ref{th:G}, the cubics
can be taken with continuously $G$-isomorphic profinite coordinate
rings if and only if $\chi(T_a^H)$ is independent of $a$ for
every subgroup $H\le G$. The simultaneous gaps on fixed spaces
can be arbitrarily large.
\end{theorem}
\begin{proof}
A continuous equivariant isomorphism identifies the sets of maps
to each finite field with both the $G$-action and Frobenius.
The version of Theorem~\ref{th:G} with all normalizer twists
gives necessity. Conversely take the padded construction of
Section~14 with $|G|\mid N$. At primes dividing $N$ eliminate
the multiplier of $Ns-1$ modulo every prime power. This gives
compatible equivariant affine spaces with the same action, hence
matches all completed local factors there.

Fix $p\nmid N$ and $m\ge1$. The finite sets of points over
$\F_{p^m}$ are isomorphic as $G\times C_m$-sets, where $C_m$ is
generated by Frobenius $F$. Indeed a subgroup projecting onto
$\langle F^r\rangle$, $r\mid m$, has the form
\[
             \langle H,(u,F^r)\rangle,\qquad
             u\in N_G(H),\quad u^{m/r}\in H .
\]
Its fixed points are exactly the $uF^r$-fixed geometric points
of $Y_a^H$, since those already satisfy $F^m=1$. The counts
agree by construction. All marks therefore agree, which determines
a finite group set by descending induction on stabilizer order.
Restrict the resulting bijection to points of exact Frobenius
period $m$. Doing this separately for every $m$ matches the closed
points equivariantly, including their residue fields with the
actions of the closed-point stabilizers.

For a matched pair let $L\le G$ be that stabilizer and $\kappa$
the identified residue field. The relative cotangent spaces are
isomorphic semilinear $L$-modules. Indeed the common ambient
cotangent representation over $\kappa$ is in each case their
direct sum with the line generated by the differential of the
invariant defining equation. The sequence splits by averaging
over $L$ and the line cancels by semisimplicity.

Here is the lifting step. Both completed local rings are power
series rings over $W(\kappa)$ by smoothness, with canonical
coefficient rings given by the unramified lifts. Start with a
$W(\kappa)$-algebra map lifting the cotangent isomorphism.
Lift equivariantly one order at a time in the target maximal
ideal. To start modulo its square, average the images of the
parameters under conjugation of the map by $L$. All conjugates
induce the same relative cotangent map, and differ by derivations
into the square-zero ideal. At every later step lift the parameters
arbitrarily and repeat the averaging. Indeed the lifts form an
affine space under derivations into the next ideal quotient,
so the average is a lift and is fixed by $L$. The limit is an
isomorphism by the formal inverse function theorem. Transport
it around each $G$-orbit of closed points and take the product
of these local isomorphisms \cite[Lemma~2.1]{JZ}.
\end{proof}

\section{Intrinsic conjugation and isomorphic complex varieties}
\begin{theorem}\label{th:conj}
Let $T_a$ be a finite list of finite pointed $C_2$-complexes with fixed basepoints. They can occur as the prescribed equivariant summands $S^B\wedge T_a$ with common $B,W$ on the complex points of smooth affine cubic integral models with ordinary isomorphic profinite coordinate rings, with $C_2$ acting by complex conjugation, if and only if $\chi(T_a)$ and $\chi(T_a^{C_2})$ are independent of $a$. The gaps for both underlying and fixed spaces may be prescribed simultaneously. The models may have all geometric fibres rational and factorial and may be formally affine at prescribed primes.
\end{theorem}
\begin{proof}
A common profinite completion gives common point counts over every finite field. With $u=1$ the trace comparison above identifies the generic alternating traces at both $1$ and complex conjugation. The second is $\chi_c(Y_a(\R))$ by the same finite-order trace argument. For smooth pure relative dimension $D$, $\chi_c(Y_a(\R))=(-1)^D\chi(Y_a(\R))$ by duality over $\F_2$; Euler characteristics are independent of the coefficient field. The dimensions are common: e.g. counts over all residue extensions of a common good prime give the dimension by Lang--Weil, or count tangent vectors over dual numbers above closed points. This proves necessity after cancellation of $W$ and the fixed or underlying sphere shifts.

For sufficiency apply the labelled $G=C_2$ construction over $\Z[1/2]$, and twist its parameter space and union of centres by $\Z[1/2,i]/\Z[1/2]$. These permutation affine spaces descend to affine spaces with free coordinate modules: in a switched pair use the real and imaginary coordinates of $z,z'$ with $z=x+iy,z'=x-iy$. In fixed coordinates use the original variables. The descended closed centre has a finite ideal presentation over $\Z[1/2]$. Clear the powers of two in its generators and apply the integral circuit construction anew, including an entry $Ns-1$ as before. At primes dividing $N$ the scheme is affine; outside $N$ its finite-field counts are the counts of the split arrangement when $i$ is in the residue field and of the twisted one otherwise. Counts of the affine bundle only involve the common padded dimensions. The count comparison proves equality over all finite fields. For smooth affine $\Z$-schemes of common relative dimension this implies profinite coordinate-ring isomorphism: point counts give the number of closed points with each residue field by M\"obius inversion, and the completed local factor at a point over $\F_q$ is $W(\F_q)[[t_1,\ldots,t_D]]$. The profinite completion is the product of these factors \cite[Lemma 2.1]{JZ}.

Over $\C$ the descended centre has conjugation equal to the diagonal involution $(\tau,c)$ in $C_2\times\langle c\rangle$. The independent error coordinates of the passage to a cubic equation contribute copies of the regular real $C_2$-representation and can be padded at will. The proof of \eqref{eq:equivariant} therefore works verbatim for this diagonal involution, including the two gap assertions.
\end{proof}

\begin{lemma}\label{lem:isomorphic}
If the inputs in Theorem~\ref{th:conj} have simplicially isomorphic underlying pointed complexes, the cubics may in addition be taken isomorphic over $\Q(i)$.
\end{lemma}
\begin{proof}
Pad the input vertex sets to a common $C_2$-set with pendant edges at the fixed basepoint. The padded underlying pointed complexes still agree: the same total number of leaves is added.

To both $P_S$ and $N_S$ add ordinary stabilizer-fixed copies until their cardinalities depend only on $|S|$, using $|P_S|-|N_S|=(-1)^{|V\setminus S|}$. Leave $S=V$ as before. After forgetting the action, for each two lists there is a permutation of selector positions and at each matched position a separate permutation of the vertex blocks taking one chamber to the other: match the signs and choose the isomorphism of its input complexes to match $S$ to its image. This works for every underlying input type occurring at the respective signs.

The independent block permutations extend to one automorphism over $\Q(i)$ of the split ambient affine space. First permute the selector coordinates. At each position its signed coordinate-permutation matrix can be chosen in $\mathrm{SL}_{k|V|}(\Z)$, since a coordinate sign preserves the block zero sets. Express this matrix in elementary matrices (signed transpositions are products of elementary matrices). Replace each $E_{uv}(c)$ in the word for position $\lambda$ by $E_{uv}(c\,t_\lambda)$. At selector $e_\lambda$ this gives the chosen matrix and all other words are identities. The product defines a polynomial automorphism with polynomial inverse, and carries the centre ideal scheme-theoretically to its mate.

After straightening the circuit variables and the translated extra coordinate, the two rows on the common base affine space generate that same ideal. For two rows $f,g$ of length $e$ generating the same ideal, $(f,0)$ and $(0,g)$ are elementarily equivalent in length $2e$: add linear combinations in the empty block to get $(f,g)$ and subtract linear combinations of $g$ to clear the first block. The corresponding multiplier change identifies the two unit fibres after adding $e$ free coordinates. Add this same affine factor to each integral cubic at the outset. It is contractible on real and complex points, preserves the counts comparison and degree, and realizes the asserted algebraic isomorphisms simultaneously.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:forms}]
On the common pointed space $K=\bigvee_j(S^m_+\wedge T_j)$ define the involution at index $a$ to act trivially on its $a$th summand and antipodally on the sphere of every other summand, fixing each smash basepoint. One can use a common finite simplicial triangulation invariant under all these commuting involutions: take an antipodal triangulation of the sphere, triangulate the products by their subdivided product cells, and take equivariant mapping cones for the common based quotients if necessary. More explicitly the based quotient collapsing $S^m\times\{*\}$ is represented by adjoining its cone in $S^m\times T_j$; equivariant cofibrancy gives the same homotopy type. The common cone apex in each wedge is a fixed basepoint. The underlying models are identical. The fixed space at index $a$ has type $S^m_+\wedge T_a$, of reduced Euler characteristic $\chi(S^m)\widetilde\chi(T_a)=0$. Apply Theorem~\ref{th:conj} and Lemma~\ref{lem:isomorphic}. The stable splitting $\Sigma S^m_+\simeq S^1\vee S^{m+1}$ follows by splitting the retraction $S^m_+\to S^0$ after one suspension. Smashing with $T_a$ gives the asserted wedge. Additional error coordinates increase $b$.
\end{proof}

\begin{corollary}\label{cor:double}
If the $T_a$ have equal Euler characteristic, one can require the single-band formula
\[
                Y_a(\R)\simeq W\vee\Sigma^b(T_a\vee T_a)
\]
with the same gap, complex algebraic isomorphism and profinite completion. In particular let $I$ be an abelian-group-valued pointed homotopy invariant on connected finite complexes, additive on wedges and transforming under suspension by an automorphism. If its value on real loci is determined jointly by the isomorphism class of the complex cubic and the profinite integral coordinate ring, then
\[
             2 I(T)=2\widetilde\chi(T) I(S^2).
\]
For targets without two-torsion this classifies $I$ itself.
\end{corollary}
\begin{proof}
Use the same underlying complex $\bigvee_i(T_i\vee T_i)$ at every index. At $a$ fix the two copies of $T_a$ and switch the two copies of each other input. The fixed complex is $T_a\vee T_a$ and its Euler characteristic is independent of $a$. Apply Theorem~\ref{th:conj} and Lemma~\ref{lem:isomorphic}. For the formula, cancel $I(W)$ and the common suspension. The value of $2I$ depends only on reduced Euler characteristic, every integer occurs as such a characteristic, and taking wedges gives an additive map on $\Z$. Its value at $1$ is $2I(S^2)$.
\end{proof}

The distinction in Figure~\ref{fig:marks} is already visible over
the rational group algebra. Write $G=C_2\times C_2$. The regular
representation splits as the sum of the four characters, with
character vectors $(\chi(g))_{g\in G}$ and inverse change of basis
$\tfrac14(\chi(g))_{\chi,g}$, with rows and columns interchanged.
Each two-element orbit contributes the trivial character and the
unique nontrivial character with the given kernel, via the sum
and difference of its basis vectors. Thus the two six-point sets
give isomorphic rational representations, although their $G$-marks
are $2$ and $0$. Theorem~\ref{eq:profinite} detects this difference
even when all the ordinary twisted counts agree.

\begin{corollary}[A finite group and complex conjugation together]
\label{eq:joint}
Let $\Gamma=G\times\langle c\rangle$ with $c$ of order two.
For a finite list of finite based $\Gamma$-complexes $T_a$ with
fixed basepoint the following are equivalent.
\begin{enumerate}
\item $\chi(T_a^L)$ is independent of $a$ for every $L\le\Gamma$.
\item Smooth affine cubics over $\Z$ with algebraic $G$-actions
and continuously $G$-isomorphic profinite coordinate rings realize
\[
             Y_a(\C)\simeq_\Gamma W\vee(S^B\wedge T_a),
\]
where $c$ acts by complex conjugation and $B,W$ are common.
\end{enumerate}
The dimension gap can be prescribed simultaneously on all fixed
spaces.
\end{corollary}
\begin{proof}
For sufficiency perform the construction of Theorem~\ref{th:G}
with the group $G\times\langle\tau\rangle$, identifying $\tau$
with the given involution of the complexes. Over $\Z[1/2]$ twist
by complex conjugation and $\tau$ as in Theorem~\ref{th:conj}.
The $G$-action commutes with the descent. For clarity, the
descended affine modules for permutation coordinates are free
over $\Z[1/2]$ with $G$ acting by signed permutations in the
sum and difference coordinates. They therefore have integral
models. Take the $G$-translates of cleared equations and pad
the gate orbits as in Section~14, with $2|G|\mid N$.
At good primes, counting the descended open on $H$-fixed points
with a normalizer twist $u$ amounts to counting the original
open with twist $u$ or $u\tau$ according as Frobenius fixes or
interchanges the two square roots of $-1$. All these counts
agree. The common affine factors for the errors and multipliers
preserve the comparison. The proof of Theorem~\ref{eq:profinite}
now applies, including at primes dividing $N$. On complex points
restrict the splitting of Lemma~\ref{lem:equivariant-split} to
$G$ and diagonal conjugation $(\tau,c)$. The additional free
gate orbits allow arbitrary common padding.

For necessity put $H=L\cap G$. The case $L=H$ follows from the
fixed-scheme counts. Otherwise $L=\langle H,uc\rangle$ with
$u\in N_G(H)$ and $u^2\in H$. Work on the smooth characteristic-zero
fixed scheme $Y_a^H$, separating its open and closed parts of each
dimension $j$. This separation is visible in the finite counts
outside finitely many primes. Indeed the fixed schemes are smooth
there by averaging, and the dimension at a rational point over
$\F_q$ is read off from the $q^j$ lifts fixed by $H$ over
$\F_q[\varepsilon]/(\varepsilon^2)$. The profinite comparison
matches these fibres, so it matches the $u$-twisted counts on
each part. Apply the trace comparison of Section~12 on that
part with complex conjugation in the Galois factor. It gives
equality of the compactly supported Euler characteristics of
the $uc$-fixed loci. Each nonempty such locus is a real manifold
of dimension $j$, since $uc$ is an antiholomorphic involution
there. Multiplying by $(-1)^j$ and summing gives equality of
ordinary Euler characteristics. Cancelling $W^L$ and the common
sphere shift proves the claim.
\end{proof}

\par\Needspace{8\baselineskip}
\begin{question}[A single real summand on one complex cubic]\label{q:single}
For connected finite based complexes $T_a$ of equal Euler
characteristic, can one require
$Y_a(\R)\simeq W\vee\Sigma^b T_a$, with an arbitrary gap, while
all $Y_a$ have isomorphic complex varieties and isomorphic
profinite coordinate rings? Corollary~\ref{cor:double} gives
two copies. One copy would remove the factor of two from its
classification of additive invariants, including invariants
valued in groups of exponent two.
\end{question}

\end{document}